\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\hypersetup{
  pdftitle={Approximating phylogenetic likelihood by Steiner trees},
  pdfauthor={Formal Phylogenetics},
  pdfsubject={Approximation of marginal log likelihood over phylogenetic trees},
  pdfkeywords={phylogenetics, maximum likelihood, Steiner tree, approximation algorithms}
}
\title[Phylogenetic likelihood and Steiner trees]{Approximating phylogenetic
likelihood by Steiner trees}
\author{Formal Phylogenetics}
\date{}

\begin{document}
\begin{abstract}
Chor and Tuller asked whether one can approximate the minimum negative
log likelihood of a phylogenetic tree within a constant factor. For
binary characters with one flip probability per edge shared across sites,
Foroughmand-Araabi and Goliaei obtained a factor of
$2\log 4+\varepsilon$. We give a deterministic polynomial-time
$(\log 4+\varepsilon)$-approximation for each fixed $\varepsilon>0$.
More generally, a deterministic $\beta$-approximation for undirected
Steiner tree gives a $(\beta+\varepsilon)$-approximation here.

The difficulty is that the likelihood sums over unknown ancestral
states. We distribute the resulting loss among edges so that every
subtree can pay for its own observations. A graph algorithm can then
use any part of a fitted tree.

We extend the reduction to symmetric models of arbitrary alphabet
size and to doubly stochastic transitions on a fixed alphabet. In the
symmetric model, a spanning tree fitted from pairs alone has sharp
factor $2(1-1/m)$ for the loss with the uniform root term removed,
where $m$ is the number of taxa.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
In a sequence alignment we observe a row for each taxon. To score an
evolutionary tree we sum over all possible sequences at its internal
vertices. If we knew those sequences, the log loss would be a sum of
separate edge costs. Summing over the sequences couples the edges.
Can we still find a tree whose loss is within a constant factor of the minimum?

Chor and Tuller asked this question in 2006
\cite[\S6, p.~743]{ct}. Their model has two states. A fair root
bit evolves down the tree by independent flips, with a probability
$p_e\in[0,1/2]$ on edge $e$. Sites are independent and share the
same edge probabilities. We fit both the topology and the probabilities
to a fully observed alignment.

Write $m\ge2$ for the number of taxa, $k\ge1$ for the number of
sites and $P_T(x)$ for the probability of a column $x$ under a tree
$T$ with its edge parameters. We minimize the modified loss
\begin{equation}\label{eq:loss}
 C_T=-\sum_{j=1}^k\log\bigl(2P_T(x^j)\bigr).
\end{equation}
Each summand is nonnegative because an observed leaf is uniform.
A zero probability gives infinite loss. Our logarithms are natural.
Chor and Tuller drop the factor $2^{-k}$ after their equation~(1)
\cite[p.~728]{ct}, though it appears in their next display.
Roch \cite[\S2, (1)]{roch} uses the normalization in~\eqref{eq:loss}.
We give guarantees for this loss and for ordinary negative log
likelihood, which adds $k\log 2$.

\subsection{The answer}
Foroughmand-Araabi and Goliaei \cite[Corollary~10]{fg} answered the
existence question affirmatively. They approximate a best assignment
of ancestral sequences and incur a factor of two in passing to
marginal likelihood. We show how to dispense with this factor.

In the graph Steiner tree problem one connects specified vertices
called terminals by a tree of minimum edge cost. Other vertices may
be used. We can transfer an approximation algorithm for this problem
directly to~\eqref{eq:loss}.

\begin{mainanswer}\label{thm:main}
Suppose that undirected Steiner tree with positive rational edge costs
admits a deterministic polynomial-time $\beta$-approximation.
For every fixed $\varepsilon>0$, a deterministic polynomial-time
algorithm returns a binary phylogeny and rational edge probabilities
with
\[
 C_{\rm out}\le(\beta+\varepsilon)\min_T C_T.
\]
The same guarantee holds for ordinary negative log likelihood.
In particular one may attain $\log 4+\varepsilon$.
\end{mainanswer}

The last assertion uses Byrka, Grandoni, Rothvo\ss\ and
Sanit\`a \cite[Theorem~3]{bgrs} with part of the error allowance.
It gives a constant for the joint optimization of topology and edge
probabilities on general inputs. Equal columns may be supplied once
with their multiplicities in binary. The guarantee is on the log loss.

\subsection{Extensions}
Does the transfer require binary characters? In the symmetric model
on $r\ge2$ states, an edge changes state with probability
$p_e\in[0,u]$, where $u=1-1/r$, and each different destination has
probability $p_e/(r-1)$. The root is uniform. We replace $2$ by $r$
in~\eqref{eq:loss} and restore $k\log r$ for ordinary loss.

\begin{extension}[Alphabet size]\label{ext:symmetric}
The main theorem holds for the symmetric model even with $r$ given
in binary as part of the input.
\end{extension}

The states need not all have the same probability of change.
A transition matrix with nonnegative entries and row and column
sums one preserves the uniform distribution. Different edges can use
different such matrices, with no common eigenvectors required beyond
the constant direction.

\begin{extension}[Doubly stochastic transitions]\label{ext:balanced}
For each fixed $r$, the main theorem holds with an arbitrary doubly
stochastic matrix on each oriented edge and a uniform root. The
output matrices have rational entries.
\end{extension}

The reduction enumerates trees on small subsets. Its dependence on
accuracy makes it expensive. What if we use only pairs? In the
symmetric model compute a minimum spanning tree on the observed rows,
with edge costs given by fitting the two rows alone. Make each
branching taxon a leaf by attaching a copy on an identity edge, and
resolve higher degrees with identity edges.

\begin{extension}[Fitted spanning tree]\label{ext:mst}
In the symmetric model this algorithm guarantees
\[
 C_{\rm out}\le 2(1-1/m)\min_T C_T.
\]
The factor is the supremum for this algorithm on positive modified
optima at each fixed $m,r$. For ordinary loss the same upper bound
holds, and the worst ratio tends to two as $m$ grows with $r$ fixed.
\end{extension}

\subsection{Prior work}
Chor and Tuller \cite[\S3.3 and \S5]{ct05} gave a sparse-data
guarantee conditional on optimal branch fitting and asked about
general inputs. Their later paper \cite{ct} proved hardness of
topology search. Roch \cite[Theorem~1]{roch} ruled out an approximation
scheme for the modified loss unless $\mathrm P=\mathrm{NP}$.
Approximating the edge fit on a prescribed tree is a separate problem,
addressed for binary data by Foroughmand-Araabi and Goliaei
\cite[Theorem~1]{fg}.

Elias and Tuller \cite[\S4.2, Lemma~4.4 and Corollary~4.5]{et}
used a spanning tree and a circular leaf tour for the ancestral
criterion, which selects one best assignment of internal states.
Foroughmand-Araabi and Goliaei \cite[Appendix~B and \S C.2]{fg}
gave the fitted spanning-tree construction with factor four for
marginal loss. Their stronger $2\log 4+\varepsilon$ guarantee
\cite[\S C.3]{fg} forms a graph by joining small trees at observed
taxa. We use that graph construction with prices computed from
marginal losses.

A stronger graph estimate immediately sharpens our guarantee.
For example, Li, Zeng, Zhang and Zhang \cite[Theorem~1.1]{li}
report a graph factor of $1.288$ in a recent preprint. Using their
result in the main theorem gives $1.288+\varepsilon$ for phylogenies.

\subsection{Proof strategy}
A graph algorithm can use just part of a small tree. Consider a star
on $A,B,C$ with hidden center $v$. The graph can connect $A$ to $B$
through $v$ but reach $C$ by a separate edge from $B$.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(304,65)
\put(12,12){\line(1,0){96}}
\put(60,12){\line(0,1){40}}
\put(60,12){\circle*{3.5}}
\put(12,12){\circle{4}}\put(108,12){\circle{4}}\put(60,52){\circle{4}}
\put(12,3){\makebox(0,0){$A$}}\put(108,3){\makebox(0,0){$B$}}
\put(60,61){\makebox(0,0){$C$}}\put(60,3){\makebox(0,0){$v$}}
\put(152,28){\makebox(0,0){$\longrightarrow$}}
\put(196,12){\line(1,0){96}}
\put(244,52){\line(6,-5){48}}
\multiput(244,13)(0,5){8}{\line(0,1){2}}
\put(244,12){\circle*{3.5}}
\put(196,12){\circle{4}}\put(292,12){\circle{4}}\put(244,52){\circle{4}}
\put(196,3){\makebox(0,0){$A$}}\put(292,3){\makebox(0,0){$B$}}
\put(244,61){\makebox(0,0){$C$}}\put(244,3){\makebox(0,0){$v$}}
\end{picture}
\end{center}
The graph omits the dotted arm. The price of the other arms must
cover the marginal loss on $A,B$ alone. The same prices must work
for every pair while adding up to the loss of the full star.

We distribute the loss of any fitted tree among its edges so that the
total is exact and every subtree pays for its own observations.
The charge on an edge measures how much observing the data changes
the conditional law of its lower endpoint. The same distribution
of costs works twice. It lets us cut a comparator into small trees
at low total cost and turn a solution of the graph problem back into
a phylogeny. For pairs it lets us bound an entire leaf tour by twice
the marginal loss.

\section{Proof of the main theorem}

\subsection{The loss on a restriction}
We first prove the inequality that lets the graph algorithm use parts
of trees. It needs only uniform marginals. We therefore work throughout
this step with doubly stochastic matrices on $r$ states. Moving the root
across an edge transposes that edge's matrix, since the joint probability
of the endpoint states $a,b$ is $K(a,b)/r$. Matrix multiplication
suppresses a vertex of degree two. In the symmetric model, writing
$U$ for the uniform matrix, the allowed matrices are
\[
 K=\theta I+(1-\theta)U,\qquad \theta=1-p/u\in[0,1].
\]
Products multiply the $\theta$'s. Thus all our models permit both
operations and contain the identity.

We work with unrooted trees whose leaves are the distinct taxon
labels. A binary tree has internal degree three. A single edge
represents two taxa. Higher degrees can be resolved with identity
edges. For a nonempty set $S$ of labels write $T[S]$ for its minimal
subtree, including all edges before any suppression. Write
\[
 C_T(S)=-\sum_{j=1}^k\log\bigl(rP_T(X_S=x^j_S)\bigr)
\]
for the modified loss with only $S$ observed. Summing out unobserved
branches gives this very loss on $T[S]$. In particular a singleton
costs zero. We use $C_T$ when all labels are retained.

\begin{lemma}[Allocation]\label{lem:allocation}
For each fitted tree $T$ of finite loss there exist charges $w_e\ge0$
such that
\begin{equation}\label{eq:allocation}
 \sum_{e\in T}w_e=C_T,\qquad
 C_T(S)\le\sum_{e\in T[S]}w_e
 \quad\text{for every nonempty }S.
\end{equation}
\end{lemma}

We use conditional relative entropy, as in the posterior calculation
of Foroughmand-Araabi and Goliaei \cite[Lemma~3]{fg}. We will need a
bound for each possible restriction with the same charges. Here is
the elementary log inequality used at a single edge.

\begin{lemma}[Conditional log loss]\label{lem:mixture}
Let $p$ be a probability vector and let $f\ge0$ have $F=\sum_b p_b f_b>0$.
Put $q_b=p_bf_b/F$ and $c=-\log F+\sum_b q_b\log f_b$, omitting zero-weight
terms. Then $c\ge0$. For any $g\ge0$ positive wherever $f$ is positive,
\[
 -\log\sum_b p_b g_b\le c+\sum_b q_b(-\log g_b),
\]
with equality for $g=f$.
\end{lemma}
\begin{proof}
Write $G=\sum_b p_b g_b$, which is positive. On the support of $q$,
apply $\log z\le z-1$ to $z=g_bF/(f_bG)$ and average. The weighted sum
of these ratios is at most one since it is a partial sum of
$p_b g_b/G$. Rearrangement gives the claim. Taking $g=1$ gives
$c\ge0$, and the definition gives equality for $g=f$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:allocation}]
It suffices to treat one column. Root the tree at an observed leaf.
A subtree with root $v$ sends a message $f(a)$, the probability of all
observations below $v$ given state $a$ there. Include a constraint
at $v$ if it is observed. Write $f_S$ for the message when only
observations in $S$ are kept. A subtree with no retained observation
sends the constant message one.

Fix $a$ with $f(a)>0$. We construct charges of total $-\log f(a)$
inside this subtree. They will satisfy two inequalities for every
nonempty set $S$ of its observations.
\begin{enumerate}
\item The paths from $v$ to $S$ pay at least $-\log f_S(a)$.
\item The minimal span of $S$ pays at least $-\log\sum_b f_S(b)$.
\end{enumerate}
The second inequality omits the common path above the span. This
distinction is important when only one branch contains retained labels.

For an observation at a single vertex both costs are zero. Joining
branches at $v$ multiplies their messages at each state. Add their
charges. This proves the first inequality. If both sides of a join
contain observations in $S$, the paths in the first inequality
form the span, and $\sum_b f_S(b)\ge f_S(a)$. If just one side
contains them, its second inequality suffices since the other
message is one.

It remains to put an edge above a subtree. At state $a$ of the new
root let $p_b=K(a,b)$ and use the child message $f$ in
Lemma~\ref{lem:mixture}. Average the child allocations at $b$ with
weights $q_b$ and charge the edge $c$. This is the relative entropy of
$q$ with respect to $p$. The equality in that lemma gives the total.
Apply its inequality to $g=f_S$ to prove the bound on root paths.
The minimal span stays inside the child. Column sums one give
\[
 \sum_a\sum_b K(a,b)f_S(b)=\sum_b f_S(b),
\]
so averaging the child bounds suffices for the span as well.

At the root observation only its prescribed state has positive
message. Its conditional probability is therefore the modified
probability $rP_T(x)$. The second inequality and addition over sites
give~\eqref{eq:allocation}. With pattern counts one multiplies each
column's charges by its multiplicity.
\end{proof}

\subsection{A connected cover by small trees}
The point of~\eqref{eq:allocation} is that we can apply a theorem
about ordinary weighted trees to a marginal likelihood. We give the
power-of-two case of the restricted Steiner bound. Traub and
Zenklusen \cite[Theorem~7.1]{tz} credit Du, Zhang and Feng \cite{dzf}
for the upper bound. Borchers and Du \cite{bd} determined the sharp
ratios. See also \cite[Theorem~1]{bgrs}.

\begin{lemma}[Restricted cover]\label{lem:cover}
Give a binary tree on $m$ labels nonnegative edge weights of total
$W$. For $h\ge1$ an integer there is a family of at most $m-1$ blocks
of labels, each of size between $2$ and $q=2^h$, such that the blocks
cover all labels and are connected through shared labels. The sum of
the weights of their spans, with repetitions, is at most $(1+1/h)W$.
\end{lemma}
\begin{proof}
Root at an observed leaf of depth zero. Choose a uniform residue
modulo $h$ and cut at all internal vertices at that depth residue.
At a cut the upper piece ends and one lower piece starts, with both
downward edges. The pieces partition the edges. Independently choose
one child by a fair coin at each internal vertex. Following the
chosen children from $v$ selects a descendant leaf $t(v)$.

Extend a piece at each lower cut $v$ by the path down to $t(v)$.
Take as its block these representatives and its original leaves.
At each cut $v$ the lower piece also includes $t(v)$, by consistency
of the choices. Thus the blocks are connected. Each piece below a cut
has between $2$ and $2^h$ lower ends, with distinct representatives.
The top piece includes the root and between $1$ and $2^{h-1}$ lower
ends, since the root has one child. There are at most $m-2$ cuts.

An edge is counted once before extension. An ancestor $j$ steps above
its lower endpoint can add a copy only by being a cut and choosing
the indicated $j$ child edges. This has probability $2^{-j}/h$ for
each eligible ancestor. The expected extra load is at most
$\sum_{j\ge1}2^{-j}/h=1/h$. The span of a block lies in its extended
piece. Taking expectations gives the required choice.
\end{proof}

\subsection{A finite list of fitted components}
We describe the algorithm with a rational $0<\xi\le1$ satisfying
$5\beta\xi\le\varepsilon$. Choose $h\ge1/\xi$ and put
$q=2^h$, $D=2q-3$. All are constants for fixed accuracy and graph
approximation factor. A component is a binary phylogeny on a block of
between $2$ and $q$ labels. It has at most $D$ edges. For every such
block we enumerate its topologies and a finite list of rational fits.
We require that for every real fit of finite loss $C$ the list contain
a fit of loss at most
\begin{equation}\label{eq:local}
 (1+\xi)C+\xi/(4m).
\end{equation}

A grid of spacing proportional to $1/k$ would be too large for
binary pattern counts. We first control rounding relative to the
distance of a transition entry from either endpoint of $[0,1]$.

\begin{lemma}[Loss on an entry grid]\label{lem:matrix}
Take a component with $d$ edges and finite loss, and let
$0\le\eta\le1$ with $4d\eta\le1$. Suppose that for every original
transition entry $a$ the new entry is at least some $b\in[0,a]$
satisfying
\[
 a-b\le(\eta/2)\min(b,1-b).
\]
Then the new component has modified loss at most $(1+8d\eta)$
times the original loss.
\end{lemma}
\begin{proof}
As $1-b\le2(1-a)$ and $b\le a$, one has
$a-b\le\eta\min(a,1-a)\le 2\eta a(1-a)$.
In one column, index compatible assignments by $u$ and let $a_{ue}$ be
the original entry on edge $e$. Write $M_u=\prod_e a_{ue}$ and
$\phi=\sum_u M_u>0$. Deleting an edge gives two components, each with
an observed leaf. Hence
$\sum_u\prod_{i\ne e}a_{ui}\le1$, the product of their modified
probabilities. As $a(2-a)\le1$,
$\sum_u M_u(1-a_{ue})\le1-\phi$. It is also at most $\phi$.

For fixed $u$ set $z_e=2\eta(1-a_{ue})\in[0,1]$. The new entries
$a'_{ue}$ satisfy
\[
 \prod_e a'_{ue}\ge M_u\prod_e(1-z_e)
 \ge M_u\left(1-\sum_e z_e\right).
\]
Summing over $u$ shows that the new modified probability is at least
$\phi-2d\eta\min(\phi,1-\phi)=\phi(1-t)$, where $0\le t\le1/2$.
For $\phi\le1/2$ use $1\le2(1-\phi)$, and otherwise use $1/\phi\le2$.
Both cases give $t\le4d\eta(1-\phi)$. Thus the loss increase is at most
$2t\le8d\eta(-\log\phi)$ by $-\log(1-t)\le2t$ and $\log\phi\le\phi-1$.
Sum over columns.
\end{proof}

\begin{lemma}[Fitting a component]\label{lem:fit}
Suppose a component has $d\le D$ edges, $k$ columns and finite loss $C$.
Use smoothing $\delta$ with $0<\delta\le1/2$ and rounding $\eta>0$ with
$16\delta kD\le\xi/m$ and $16\eta D\le\xi$, where $0<\xi\le1$.
Smoothing every matrix towards the uniform matrix and applying
the entry grid of Lemma~\ref{lem:matrix} gives finite loss at most
$(1+\xi)C+\xi/(4m)$.
\end{lemma}
\begin{proof}
Each compatible assignment retains at least $(1-\delta)^d$ times
its probability. The smoothed column loss is at most the original
loss plus $2d\delta$, using $-\log(1-\delta)\le2\delta$.
Apply Lemma~\ref{lem:matrix} after smoothing. Summing over the
columns gives $(1+8d\eta)(C+2dk\delta)$, at most
$(1+\xi/2)(C+\xi/(8m))$. Nonnegativity of $C$ gives the bound.
\end{proof}

Use $\eta=\xi/(16D)$ and $\delta=\xi/(16kmD)$.
Smoothing means replacing $K$ by $(1-\delta)K+\delta U$.
On a rational interval $[l,v]\subset(0,1)$ form a mesh starting at
$l$ by the rule
\begin{equation}\label{eq:grid}
 t\longmapsto\min\{v,t+(\eta/2)\min(t,1-t)\}.
\end{equation}
Round down to the largest grid point at most the entry. This satisfies
the gap in Lemma~\ref{lem:matrix}. The number of points is
$O(1+\eta^{-1}(\log(1/l)+\log(1/(1-v))))$.
Indeed $t$ first grows geometrically, then $1-t$ decreases
geometrically, until the final cap. Each step is affine with fixed
rational coefficients on its half of the interval. The bit lengths
grow at most linearly in the number of steps, apart from the bit
lengths of the endpoints.

In the binary model a smoothed diagonal entry lies in
$[1/2,1-\delta/2]$. Enumerate this grid independently on each
component edge, taking the other entry to be its complement.
Rounding the diagonal down only increases the other entry. Thus
Lemma~\ref{lem:fit} proves~\eqref{eq:local}. Every listed matrix has
strictly positive entries.

\subsection{From components to a graph}
We need prices on individual edges because the graph algorithm is free
to use just a connected portion of a component.

\begin{lemma}[Pricing the edges]\label{lem:prices}
Let $U$ be a fitted component with $d$ edges and finite loss. Let $\delta>0$
and let $b_A$ be upper estimates for the losses $C_U(A)$ with error at most
$\delta$, for all sets $A$ of at least two of its labels. The program
\[
 \min\sum_e y_e,\qquad
 y_e\ge\delta,\qquad
 \sum_{e\in U[A]}y_e\ge b_A
\]
has optimum at most $C_U+d\delta$.
\end{lemma}
\begin{proof}
Add $\delta$ to each charge in Lemma~\ref{lem:allocation}. Each constrained
span has at least one edge, so the resulting vector satisfies all constraints.
\end{proof}

For each listed component apply Lemma~\ref{lem:prices} with lower
bound $\rho=\xi/(2mD)$. Use rational estimates with error at most
$\rho$ and solve the program over the rationals. Make a copy of the
component with these edge prices. Identify all copies of a taxon,
keeping the other vertices private to their respective copies. The
taxa are the terminals of the resulting graph. If edges are parallel,
keep a cheapest copy and its identity. This preserves connectivity
and can only decrease the price of a proposed connection. Prices are
strictly positive and every pair of terminals has a connection.

Take any comparator $T$ of finite loss. For each block $S$, suppress
degree-two vertices in $T[S]$ to get a component of loss $C_T(S)$.
By~\eqref{eq:local} and Lemma~\ref{lem:prices} some listed copy connects
$S$ for at most $(1+\xi)C_T(S)+\xi/m$.

\begin{lemma}[Cost in the graph]\label{lem:graph}
Suppose that for every block $S$ of size between $2$ and $q$ the graph
connects its terminals at cost at most $(1+\xi) C_T(S)+\xi/m$.
Then any $\beta$-approximate Steiner tree costs at most
$\beta((1+\xi)^2 C_T+\xi)$ provided $1/h\le\xi$ and $q=2^h$.
\end{lemma}
\begin{proof}
Apply the weighted cover of Lemma~\ref{lem:cover} to the charges in
Lemma~\ref{lem:allocation}. For each block take a connecting edge set at
the stated cost. Their union connects all terminals, since any cut
separating terminals separates a pair in some block. Nonnegative prices
make its cost at most the sum over the blocks, even if some edges occur
more than once. The sum of $C_T(S)$ over the cover is at most
$(1+\xi)C_T$ by the two lemmas. There are at most $m$ blocks. The
approximation guarantee gives the bound.
\end{proof}

\subsection{From a graph tree to a phylogeny}
Run the graph algorithm. Repeatedly remove nonterminal leaves.
This preserves terminal connectivity and never increases cost.

\begin{lemma}[Decoding]\label{lem:decode}
The pruned tree gives a phylogeny of modified loss at most its price.
\end{lemma}
\begin{proof}
In the graph tree, take the maximal connected parts belonging to a single
component. Their edge sets partition the selected edges. Every part has
only terminals as leaves, by privacy of the internal vertices and pruning.
Thus its edges form exactly the span of its terminal set $A$ within that
component, even when the graph tree uses several parts of the component.
Its modified loss is $C_U(A)$ and is covered by the prices of those
edges by the constraints in Lemma~\ref{lem:prices}. The parts meet only in prescribed states, so the sum over hidden
states factors. For each column the modified probability is the product
of the modified probabilities of the parts. Taking negative logarithms
and interchanging the sums gives the asserted inequality.
\end{proof}

For clarity, orient the graph tree away from a terminal. Within each
part transpose any reversed matrices. A part has its own hidden
vertices and the product of its transition entries has no root factor.
Thus even a terminal shared by many parts contributes no extra
normalization. To obtain the required binary tree, suppress hidden
vertices of degree two. Where a taxon is a branching vertex, give it a
pendant copy by an identity edge and move the label to the copy.
Resolve higher degrees by identity edges. In the sum over states,
each such edge forces equality at its endpoints. These operations
preserve the loss.

\subsection{Accuracy and bit complexity}
If all columns are constant, identity edges give zero modified loss.
Otherwise one column contains a specified disagreement. The pair
probability with the root factor removed is at most $1/2$, since
multiplication preserves the binary family. Consequently $C_T\ge
\log 2>1/2$ for every comparator. The following implication isolates
what the construction needs from the model.

\begin{proposition}[Transfer]\label{prop:transfer}
Suppose the component lists satisfy~\eqref{eq:local}, the allocation
and decoding lemmas apply, and $C_T\ge1/2$. Then the constructed
output satisfies $C_{\rm out}\le(\beta+\varepsilon)C_T$.
\end{proposition}
\begin{proof}
Apply Lemmas~\ref{lem:graph} and~\ref{lem:decode} to obtain
\[
 C_{\rm out}\le\beta\bigl((1+\xi)^2C_T+\xi\bigr)
 \le\beta(1+5\xi)C_T\le(\beta+\varepsilon)C_T.
\]
Here $\xi^2\le\xi$ and $\xi\le2\xi C_T$.
\end{proof}

\begin{proof}[Proof of the main theorem]
Apply Proposition~\ref{prop:transfer} to every comparator in the
positive case. A minimum exists by compactness and continuity of the
likelihood on each of finitely many binary topologies. Restoring the
root loss preserves every factor at least one.

There are $O(m^q)$ blocks. For each block the number of topologies
is bounded in terms of $q$, and the grid size is polynomial in the
input length. Only a bounded number of parameters are chosen per
component. For each of its restrictions and each supplied pattern
compute the modified probability by summing over the internal states.
On a bounded component and fixed alphabet this is rational arithmetic
of polynomial bit length.

To get the required upper estimates, approximate each negative log
from above with error at most $\rho/k$, then sum with multiplicities.
For a positive rational argument, shift by a power of two to $z\in[1,2]$.
In the series
\[
 \log z=2\sum_{j\ge0}\frac{1}{2j+1}
 \left(\frac{z-1}{z+1}\right)^{2j+1}
\]
successive terms decrease by a factor of at least nine when $z>1$.
The same formula bounds $\log 2$. Allow for its integer multiplier
when bounding the total tail. The exponent of the shift is bounded
by the bit length of the rational. Rational partial sums with geometric
tail bounds therefore give enclosing intervals of the required width
in polynomial time.

The price program has constant dimension and a bounded number of
constraints. It has a minimizing vertex since it is feasible with
positive lower bounds on every variable and bounded cost sublevel
sets. Enumerating vertices yields rational prices of polynomial
bit length. The graph algorithm thus receives a polynomial-size
instance. Products of rational transition matrices on paths also
have polynomial bit length, as one can use the product of the edge
denominators. This proves the running-time and output claims.
\end{proof}

\section{When the alphabet is part of the input}

\begin{proof}[Proof of Theorem~\ref{ext:symmetric}]
The issue is how to evaluate a small tree when even one row of its
transition matrix might be too large to write down. A transition
matrix in this model is specified by its common diagonal entry. The smoothed diagonal lies
in $[1/r,1-\delta u]$. Use~\eqref{eq:grid} on this interval. Rounding
down increases every off-diagonal entry. Lemma~\ref{lem:fit} applies,
and the grid size is polynomial in $\log r$ and the input length.
Path products use the single coefficient $\theta$. A specified
disagreement has modified probability at most $u/(r-1)=1/r$, so
the same zero test and lower bound apply.

For a column on a component let $s\le q$ be the number of states it
uses. Keep these states individually and group all remaining states
into a single class if that class is nonempty. Conditional likelihoods
of a subtree agree for every possible starting state in that class,
by symmetry. From a named state the transition probability into the
class is $(r-s)p/(r-1)$. From the class the probability to each named
state is $p/(r-1)$ and that to the class is $1-sp/(r-1)$. Propagate
the messages on these classes, multiplying the class term by $r-s$
when summing over the root states. This computes each probability with
a bounded number of rational operations. The remaining steps of
Section~2, including Proposition~\ref{prop:transfer}, apply.
\end{proof}

\section{Doubly stochastic evolution}

Here the alphabet size is fixed. The construction in Section~2 uses
transposition and multiplication, which preserve double stochasticity.
We must build the finite lists without losing these constraints. We
must also recognize zero loss, since a deterministic permutation can
give a change with certainty.

\begin{lemma}[Completing a grid matrix]\label{lem:fill}
A nonnegative matrix $L$ with row and column sums at most one is
dominated entrywise by a doubly stochastic matrix on the same states.
\end{lemma}
\begin{proof}
Let $a_i,b_j$ be the row and column deficits, respectively.
Their totals are equal to a common $s$. If $s=0$, all deficits vanish.
Otherwise add $a_i b_j/s$ to entry $ij$. The sums increase by the
required amounts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext:balanced}]
Use the same smoothing, so every entry lies between $\delta/r$ and
$1-\delta/r$. Enumerate arrays of points of~\eqref{eq:grid} on this
interval, discarding those whose row or column sums exceed one.
Complete each remaining array by Lemma~\ref{lem:fill}. The entrywise
floors of any smoothed matrix occur on this list before completion.
Completion only increases entries, so Lemma~\ref{lem:fit} gives the
required accuracy. The number of entries per matrix is fixed.
Prices and the graph tree can be computed as before.

For each pair of rows consider the relation between their states
across the observed columns. If every such relation is a partial
bijection, use a star with the first row at its center. On each
edge extend the corresponding partial bijection to a permutation.
The first row is attached by an identity edge. The modified probability
of every column is one.

Otherwise some pair, in one of the two orientations, contains the
same initial state followed by two different states in two columns.
The corresponding entries of its path matrix sum to at most one.
Their product is at most $1/4$. The modified probabilities of the
full columns are bounded above by these entries, so $C_T\ge\log 4$.
This proves the converse to the zero test and supplies the gap for
Proposition~\ref{prop:transfer}.
\end{proof}

\section{What the fitted spanning tree guarantees}

\subsection{Computing the tree from Hamming distances}
For two taxa at Hamming distance $d$ the pair loss depends only on
$d$, the alphabet size and the alignment length. For a change probability $p$ write
\[
 L_d(p)=-(k-d)\log(1-p)-d\log(p/(r-1)),
\]
where a zero count contributes zero. We first verify the formula
for a pair inside an arbitrary fitted tree.

\begin{lemma}[Pair marginals]\label{lem:paths}
In the symmetric model the marginal channel for an ordered pair of
taxa is symmetric, with a common change probability $p\in[0,u]$ over
all sites. Its modified loss is $L_d(p)$.
\end{lemma}
\begin{proof}
Write $U$ for the uniform matrix. The kernels
$\theta I+(1-\theta)U$, $0\le\theta\le1$, are doubly stochastic.
Multiplication multiplies $\theta$ since $U^2=U$.
Erase the other observations. An empty branch has message one, while
a branch carrying just one observation has the path kernel evaluated
at its observed endpoint, by induction from the identity. At the fork
where the pair separates, the sum of the product of these messages is
the entry of their composed path kernel, by symmetry. Higher edges
leave the sum unchanged by column stochasticity. This argument includes
the case where an observation sits at the fork. For a repeated taxon
the entry is one, as given by the empty path. With $\theta$ the product
on the path take $p=u(1-\theta)$. Every pair observation has positive
mass when the full column does, as in Lemma~\ref{lem:allocation}.
A disagreement therefore implies $p>0$.
Summing the negative logs gives the claim.
\end{proof}
\begin{lemma}[Fitting a pair]\label{lem:pair}
For $d$ disagreements in $k$ sites, $p_d=\min(d/k,u)$ minimizes
$L_d$ on $[0,u]$.
The order of $W_d=L_d(p_d)$, including ties, is the order of
$\min(rd,(r-1)k)$.
\end{lemma}
\begin{proof}
If $d=0$ the minimum is zero at zero. For $d>0$ the loss at zero is
infinite. Put $a=p_d>0$. The tangent inequality for the logarithm gives
\[
 L_d(p)-L_d(a)\ \ge\
 (p-a)\left(\frac{k-d}{1-a}-\frac d a\right)
 =\frac{(p-a)(ka-d)}{a(1-a)}.
\]
The last expression is zero if $a=d/k$, and otherwise both numerator
factors are nonpositive. The inequality is strict for $p\ne a$ because
$d>0$. For $d<l$, evaluate both losses at $p_l$. Their difference
$L_l(p_l)-L_d(p_l)$ is $(l-d)\log((r-1)(1-p_l)/p_l)$, nonnegative
and strictly positive if $p_l<u$. When $p_l=u$ and $p_d<u$, uniqueness
for $d$ gives strictness as well. Once both fits are clipped the weights
are $k\log r$. These alternatives give the stated order.
\end{proof}

Use the integer keys of Lemma~\ref{lem:pair} in a minimum spanning
tree algorithm. The cut rule uses only the order, so the result is
minimum for $W_d$. Fit $p_d$ on each selected edge. With $n$ supplied
patterns the Hamming counts require $O(m^2 n)$ integer operations,
and dense Prim takes $O(m^2)$ key comparisons. There is no logarithm
to evaluate. Each key has $O(\log(rk+1))$ bits.

\subsection{Comparison with a marginal optimum}
The classical leaf-tour argument uses a weighted tree. Here we can
supply its weights by Lemma~\ref{lem:allocation}. The relevant property
of the tour is part of Semple and Steel's characterization
\cite[Theorem~3.2]{ss}.

\begin{lemma}[Circular order]\label{lem:tour}
There is a cyclic enumeration of the taxa in which the consecutive
paths use each edge at most twice.
\end{lemma}
\begin{proof}
Read the leaves from left to right, starting at the root observation.
For each edge its child subtree forms a contiguous block, by recursive
concatenation of the leaf lists. A path between two leaves uses that
edge only if exactly one of them belongs to this block. In cyclic order
the only possible crossings are just before the block and at its last
leaf. They are distinct positions even when the tree has two leaves.
\end{proof}

\begin{lemma}[Opening the tour]\label{lem:delete}
Deleting any one occurrence from the cyclic list of consecutive pairs
leaves a connected graph.
\end{lemma}
\begin{proof}
A cut missed by the remaining pairs has constant indicator along
each of them. A cyclic shift preserves the sum of the indicators,
so the values agree also across the deleted pair. The indicator is
therefore constant around the cycle.
\end{proof}

\begin{proof}[Proof of the bound in Theorem~\ref{ext:mst}]
Take the cyclic order of Lemma~\ref{lem:tour} on any comparator $T$
of finite loss. Let $S_j$ be the pair starting at position $j$ and
$d_j$ its distance in the data. Lemmas~\ref{lem:paths}, \ref{lem:pair}
and~\ref{lem:allocation} give
\begin{equation}\label{eq:tourcost}
 \sum_{j=1}^m W_{d_j}\le\sum_{j=1}^m C_T(S_j)
 \le\sum_{j=1}^m\sum_{e\in T[S_j]} w_e\le2C_T,
\end{equation}
where $w_e$ on the right are the comparator charges. Deleting a
heaviest pair saves at least the average weight. By
Lemma~\ref{lem:delete} the minimum spanning tree costs at most the
remaining sum, hence at most $2(1-1/m)C_T$.

In the binary realization each internal vertex has its state fixed by
an observed row and the identity edges. Thus for each column the sum
over assignments gives the product of the fitted pair entries. The
entries are positive on observed columns. Summing their negative logs
over sites gives exactly the fitted weights. Adding the common root
cost preserves the factor.
\end{proof}

\subsection{Sharpness}
Tuffley and Steel \cite[\S6.4]{ts} studied the effect of adding constant
sites on the relation between parsimony and likelihood. For the next
comparison it suffices to keep one summand of a star likelihood.

\begin{proof}[Proof of sharpness in Theorem~\ref{ext:mst}]
Take $k\ge\max(m,4)$. Include a column for each taxon that has state
one there and zero elsewhere. Fill the remaining columns with zeros.
Each pair disagrees twice, so the algorithm pays $(m-1)W_2$. In the
star with all pendant probabilities $1/k$, keep the term with center
state zero at each column. Its contribution to the modified likelihood over all columns is
\[
 (1-1/k)^{m(k-1)}[k(r-1)]^{-m}.
\]
The star costs at most $mW_1$, also after binary resolution or
suppression of the center for $m=2$.

For fixed $a=1,2$ the cost is
\[
 W_a=(k-a)(-\log(1-a/k))+a\log k+a\log(r-1)-a\log a.
\]
The first term is between zero and $a$, by $\log z\le z-1$
applied to $1/(1-a/k)$. Thus $W_a/\log k\to a$ and
\begin{equation}\label{eq:limit}
 \lim_{k\to\infty}\frac{(m-1)W_2}{mW_1}=2(1-1/m).
\end{equation}
This lower bound on the limiting ratio matches the upper bound.
For ordinary loss take $m=k\to\infty$. The added $k\log r$ is
negligible compared with $k\log k$, giving the limit two.
\end{proof}

\section{Discussion}

\subsection{Mathematical implications and limitations}
The sum over ancestral states can reduce the loss relative to a best
assignment. The edge charges retain that reduction, even if the graph
algorithm uses only part of a fitted tree. The singleton example shows
why using only observed rows as vertices eventually costs a factor
of two. The graph reduction can instead select hidden vertices whose
states are summed out.

Uniform marginals enter when we remove the common path above a set of
observations. With nonuniform marginals the transpose need not give
the reverse transition, and the unweighted sum in the allocation
proof need not be preserved. Theorems~\ref{ext:symmetric}
and~\ref{ext:balanced} also use closure under composing edges.
An arbitrary doubly stochastic matrix need not come from a
continuous-time substitution process. A molecular clock would
add constraints between edges that the component fits ignore.

\subsection{Open questions and promising directions}
Can one attain a factor $2-c$ for some fixed $c>0$ independent of
$m$, with running time comparable to the spanning-tree algorithm?
A natural test is to fit triples. Each triple allows a hidden branching
point, and there are only $\binom m3$ choices of its leaves.
One would need a fast way to fit each triple and to choose among
overlapping triples while controlling the total loss.

Can the allocation be extended to a specified nonuniform stationary
distribution? A possible starting point is to charge a subtree
for the distribution of the state at its highest vertex as well
as for its edges. The extra terms must be controlled whenever two
components meet at the same observed taxon.

\subsection{AI usage}
The-Anh Vu-Le directed the research. AI tools developed the proofs,
wrote the article and software, and formalized the mathematical
arguments. Separate AI reviews examined prior work, the proofs,
the formal statements and the exposition. No human verification of
the mathematics is claimed.

\subsection{Lean formalization}
The Lean library \cite{lean} defines likelihoods by recursive
conditional probabilities. It proves the allocation for doubly
stochastic trees, including pattern multiplicities. It proves the
rounding bounds for finite sums over compatible assignments given
the probability and edge-deletion bounds, matrix completion, and
feasibility of the price inequalities. It proves the graph comparison
and transfer given the restricted cover, the local connection bound,
the gap, the graph approximation guarantee and the partition and
factorization of the decoded tree.

For Theorem~\ref{ext:mst} Lean constructs the tour, derives the pair
law, verifies clipping and the key order, and proves the approximation
given a minimum connected edge set and a tree realizing its fitted
product. It verifies the limit in~\eqref{eq:limit}. The graph
constructions, geometric cover argument, zero tests, rational algorithms
and complexity analysis are on paper, as are the realization by identity
edges, the singleton construction and the growing-size sharpness argument.

\end{document}